\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{array}
\usepackage[section]{placeins}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Improved lower bounds for mixed van der Waerden numbers},pdfauthor={Alexander Wagner}}
\usepackage[a4paper,margin=2.8cm]{geometry}

\theoremstyle{definition}
\newtheorem{definition}{Definition}
\theoremstyle{plain}
\newtheorem{lemma}{Lemma}

\newcommand{\zert}[1]{\par\medskip\noindent #1\par\nopagebreak\smallskip\noindent}

\title{Improved lower bounds for mixed van der Waerden numbers}
\author{Alexander Wagner}
\makeatletter
\g@addto@macro\@setauthors{\par\vspace{6pt}{\centering\footnotesize TU Wien\textsuperscript{1}\par}}
\makeatother
\date{27 December 2026}

\begin{document}

\begin{abstract}
In every colouring of $\{1, \dots, N\}$ with $r$ colours and prescribed lengths
$k_1, \dots, k_r$, some colour $i$ contains an arithmetic progression of length $k_i$, provided
$N$ is large enough. The least such $N$ is the van der Waerden number $W(r; k_1, \dots, k_r)$; if
all lengths equal $m$, we write $W(r; m)$. We give new lower bounds and exact values for
mixed (off-diagonal) cases, mainly with lengths $3$ and $4$; many of them improve published
bounds. They are obtained by exploiting classical search methods and making use of available
lemmas for problem reduction. Additionally, we verify some very recent exact values of
$W(r; 2, \dots, 2, 3, 3)$ and recheck others (with one exception), i.e.\ cases with mainly $2$s and two lengths
$3$.
\end{abstract}

\maketitle
\footnotetext[1]{TU Wien, Karlsplatz 13, 1040 Vienna, Austria. Email:
\texttt{alexander.aw.wagner@student.tuwien.ac.at}. ORCID: \texttt{0009-0005-8492-2292}.}
\setcounter{footnote}{1}

\section{Introduction}

One may consider the following problem: given a positive integer $r$ and an initial segment
$\{1,\dots,N\}$, assign to each number one of $r$ classes, called \emph{colours}, such that no
colour contains an arithmetic progression (AP) of length $m$; that is, there are no numbers $a$
and $u \ge 1$ such that $a, a+u, a+2u, \dots, a+(m-1)u$ all have the same colour. The problem is
thus defined by three numbers: $r$, the length $m$ and the largest number $N$ of the segment,
i.e.\ $(r, m, N)$.

Van der Waerden proved, 99 years ago at the time of writing \cite{vanderWaerden1927}, that for
every $(r, m)$ there is an $N$ such that no such colouring is possible. The least such $N$ is the
van der Waerden number $W(r; m)$.

We need not restrict the forbidden length to be the same for all colours. Assigning to each
colour $i$ its own length $k_i$ gives the mixed van der Waerden numbers
$W(r; k_1, \dots, k_r)$. Landman, Robertson and Culver noted that the study of these numbers
had received relatively little attention \cite[Section~1]{LandmanRobertsonCulver2005}. This
seemingly remains accurate in general; special cases, however, in particular $W(2; 3, k)$, have
seen renewed interest \cite{Green2021,Hunter2022,Kullmann2010}. Some improvements have been made by Ahmed
\cite{Ahmed2009,Ahmed2011,Ahmed2013}, Kouril \cite{Kouril2012} and others.

In this note we give new lower bounds for mixed van der Waerden numbers and exact values, and
verify (and correct one) some new values found in~\cite{Ochocki2026}. Every new bound was obtained
by finding a valid colouring and is accompanied by a certificate in the appendix (including a Lean
certificate for some); for exact values a solver answer and for some a proof log is given. Values
from cases with $W(r; 2, \dots, 2, 3, 3)$ were verified by their given certificates, and upper
bounds were checked according to Table~\ref{tab:exact}.

\section{Preliminaries}

\begin{definition}\label{def:mixed}
Let $r \ge 1$. A tuple $(C_1, \dots, C_r)$ is called a \emph{colouring} of $\{1,\dots,N\}$ with $r$
colours if $C_1 \cup \dots \cup C_r = \{1,\dots,N\}$ and $C_i \cap C_j = \emptyset$ for all
$i \ne j$; here $n \in C_i$ means that $n$ is coloured with the $i$-th colour.

If lengths $(k_1, \dots, k_r)$ with $k_i \ge 2$ are given, where $k_i$ is associated with the
respective colour $i$, then $(C_1, \dots, C_r)$ is called a \emph{valid colouring} if for no
colour $i$ and no $a$, $u \ge 1$ the arithmetic progression $a, a+u, \dots, a+(k_i-1)u$ lies in
$C_i$.

The (mixed) van der Waerden number $W(r; k_1, \dots, k_r)$ is the least $N$ for which no valid
colouring of $\{1,\dots,N\}$ exists; if all $k_i$ equal $m$ we write $W(r; m)$.
\end{definition}

Van der Waerden~\cite{vanderWaerden1927} proved by double induction that such an $N$ exists.
This extends to the mixed case. A colouring that is valid for lengths $(k_1, \dots, k_r)$ remains
valid if any $k_i$ is increased, since a progression of the larger length contains one of the smaller
length. Hence $W(r; k_1, \dots, k_r) \le W(r; m)$ with $m = \max_i k_i$.

Clearly, by the above definition, it follows that a valid colouring of $\{1, \dots, N\}$ establishes
that $W(r; k_1, \dots, k_r) > N$.

\medskip
\subsection*{Certificates}
A \emph{certificate} of a valid colouring $(C_1, \dots, C_r)$ of $\{1, \dots, N\}$ is the word
$c_1 c_2 \cdots c_N$, where $c_n$ is the colour of $n$, i.e.\ $n \in C_{c_n}$ for $n = 1, \dots, N$.
Each certificate that proves a lower bound is shown in the appendix.
Every certificate was checked against Definition~\ref{def:mixed} by independently written programs;
for the cases with $r \le 5$ a Lean~4~\cite{deMouraUllrich2021} and an Agda~\cite{BoveDybjerNorell2009} proof of validity
accompany this note.

We write $[N] = \{1, \dots, N\}$.

\begin{lemma}[cf.~{\cite[Theorem~10]{Kullmann2010}}]\label{lem:twos}
Given a colouring problem in $r$ colours with lengths
$(k_1, \dots, k_h,\allowbreak k_{h+1}, \dots, k_r)$ on $[N]$, where $k_i = 2$ for $i < h + 1$, and colourings for $r - h$
colours $(C'_1, \dots, C'_{r-h})$ with the same lengths as $k_i$ for all other $i$: if there is a
colouring $(C'_1, \dots, C'_{r-h})$ such that one has $h$ or fewer elements $a_l$ such that at least
one is in every AP of length $k'_i = k_{h+i}$ in $C'_i$, then there is a valid colouring
$(C_1, \dots, C_r)$; conversely, for a valid colouring $(C_1, \dots, C_r)$ on $[N]$ there exists a
colouring $(C'_1, \dots, C'_{r-h})$ and $h$ or fewer elements $a_l$ such that the colouring has at
least one $a_l$ in every AP of length $k'_i$ in $C'_i$.
\end{lemma}

\begin{proof}
First, the converse is proven. By assumption, $(C_1, \dots, C_h, C_{h+1}, \dots, C_r)$ is valid, and
thus $\bigcup_{i \le h} C_i$ has at most $h$ elements. Now let $(C'_1, \dots, C'_{r-h})$ be a colouring
with $C_{h+j} \subseteq C'_j$ for every $j$, such that
$C'_j = C_{h+j} \cup \bigl(\bigcup_{i \in I_j} C_i\bigr)$ for disjoint sets
$I_1, \dots, I_{r-h}$ with union $\{1, \dots, h\}$, i.e.\ every element of $C'_j \setminus C_{h+j}$
was in a colour $i \le h$. Since $C_{h+j}$ cannot contain an AP of length $k_{h+j}$ and
$k'_j = k_{h+j}$, it follows that every AP of length $k'_j$ in $C'_j$ must contain an element of
$\bigcup_{i \le h} C_i$.

If, on the other hand, one can find at most $h$ elements such that one of them is in every AP of
length $k'_j$ in $C'_j$, one can construct a valid colouring by just letting $C_1, C_2, \dots, C_h$
contain at most one of these elements each, which means that they contain no AP of length $2$, and
letting $C_{h+j}$ be exactly the colouring $C'_j$ without any of these elements; thus one has a
valid colouring, since these elements intersect every AP.
\end{proof}

\section{Methods}\label{sec:methods}

We use multiple algorithms which have been successfully employed and described in the
literature (tabu search~\cite{Glover1989,Mouhib2026},
simulated annealing~\cite{KirkpatrickGelattVecchi1983}, SAT solving under
assumptions~\cite{Heule2017,BiereEtAl2024}) and adapt them with known heuristics, like Heule's
symmetries~\cite{Heule2017} and Rabung's method~\cite{Rabung1979}. Additionally, problem reduction
following Kullmann~\cite[Theorem~10]{Kullmann2010} was used. Results and cases found
unsatisfiable were stored in a library, so that later runs of the search could exclude them
immediately.

Known constructions and simplifications were used to inform the heuristics of the algorithms.
These include:
\begin{itemize}
\item Colours of the same length are interchangeable.
\item Reflection symmetry: if $(C_1, \dots, C_r)$ is a valid colouring of $\{1, \dots, N\}$, then so
is its image under $\sigma\colon n \mapsto N + 1 - n$. In particular, a colouring is reflection
symmetric if its image under $\sigma$ is the same colouring, either exactly, i.e.\ symmetric around
the middle, or after a permutation $\pi$ of the colours; both can be made assumptions for the search.
\item Multiplier symmetry: the method is explained in~\cite{Rabung1979,RabungLotts2012}.
\item Colourings that consist of repeated blocks, i.e.\ with $c_{n+x} = c_n$ on some part of
$\{1, \dots, N\}$, have period $x$.
\end{itemize}

Lemma~\ref{lem:twos} allows algorithms which struggle with a lot of colours, because these colours
are interchangeable, to search instead for colourings of the reduced problem, allowing for up to $h$
numbers being virtually in an AP of forbidden length, which proved valuable.

It also follows from Lemma~\ref{lem:twos} that one can optimize even further: since reflections of a
colouring (see above) are again valid colourings, one does not lose any colourings when one allows
only $\lfloor h/2 \rfloor$ of these elements in $\{1, \dots, \lfloor N/2 \rfloor\}$.

\section{Cases with lengths $2$}\label{sec:twos}

For cases with only lengths $2$ and some other lengths, $W(r; 2, \dots, 2, k_1, \dots, k_i)$ with
$r - i$ colours with length $2$ is abbreviated as $w_2(r; k_1, \dots, k_i)$
(cf.~\cite{LandmanRobertsonCulver2005}).

\subsection*{New lower bounds}
We were able to improve Ahmed's bound for $W(4; 2,3,4,4)$~\cite{Ahmed2009} and the bound for the
variant $W(10; 2, \dots, 2, 3, 3, 3)$ with seven lengths $2$ (Table~\ref{tab:twos}).

\begin{table}[ht]
\centering\small
\begin{tabular}{lr@{\,}l>{\raggedright\arraybackslash}p{4.6cm}}
\toprule
case & \multicolumn{2}{l}{lower bound} & found by \\
\midrule
$w_2(4; 3,4,4)$ & $>$ & $94^{*}$ ($> 93$ \cite{Ahmed2009}) & tabu search \cite{Glover1989,Mouhib2026} \\
$w_2(10; 3,3,3)$ & $>$ & $55^{*}$ ($> \mathit{52}$) & CaDiCaL \cite{BiereEtAl2024} \\
$w_2(12; 3,3,3)$ & $>$ & $59^{*}$ ($> \mathit{54}$) & CaDiCaL \cite{BiereEtAl2024} \\
$w_2(17; 3,3,3)$ & $>$ & $66^{*}$ ($> \mathit{59}$) & CaDiCaL \cite{BiereEtAl2024} \\
$w_2(6; 3,9)$ & $>$ & $114^{*}$ ($> \mathit{107}$) & CaDiCaL \cite{BiereEtAl2024} \\
\bottomrule
\end{tabular}
\caption{Lower bounds for cases with lengths $2$. Values new in this note are marked with $*$; the
old value is given in brackets. Values in italics are not stated as such in the literature but follow
directly from $w_2(9; 3,3,3) = 52$ \cite{OEIS-A217008} and $w_2(5; 3,9) = 107$ \cite{Kouril2012}.}\label{tab:twos}
\end{table}

\subsection*{Verification of newly claimed values}
Using a backtracking algorithm, Ochocki~\cite{Ochocki2026} claimed new exact values.
In the paper, certificates are given for each case, and they were checked for the cases
$w_2(r; 3,3)$. We found them to be valid colourings. For upper bounds one needs to trust the
algorithm, as no proof logs accompany the paper, and so it was independently checked with
CaDiCaL~\cite{BiereEtAl2024}, using the reduction lemma, whether the upper bounds were correct.
They are, except for $r = 29$ (Table~\ref{tab:exact}).\footnote{This was confirmed by the author
of~\cite{Ochocki2026} in personal communication to be an off-by-one error.} For $r \ge 32$ the upper
bound rests on an unsatisfiability answer of CaDiCaL; proof logs were not produced because of their
size. The answers agree with \cite{Ochocki2026}, which uses a different algorithm.

\begin{table}[ht]
\centering\small
\begin{tabular}{rll}
\toprule
$r$ & $w_2(r; 3,3)$ & proof of the upper bound \\
\midrule
29 & $66^{*}$ ($65$) & DRAT proof, checked with drat-trim \\
30 & $69$ & DRAT proof, checked with drat-trim \\
31 & $70$ & DRAT proof, checked with drat-trim \\
32 & $71$ & solver answer, no proof log \\
33 & $73$ & solver answer, no proof log \\
34 & $74$ & solver answer, no proof log \\
35 & $75$ & solver answer, no proof log \\
\bottomrule
\end{tabular}
\caption{Exact values of $w_2(r; 3,3)$ from \cite{Ochocki2026} (for $r = 29$ also
in \cite{OEIS-A217005}): verified for $r = 29, 30, 31$ (DRAT proofs checked with
drat-trim~\cite{WetzlerHeuleHunt2014}) and rechecked for $r = 32, \dots, 35$ (unsatisfiability answer
of CaDiCaL~\cite{BiereEtAl2024}, no proof log). A corrected value is marked with $*$; the previously
stated value is given in brackets.}\label{tab:exact}
\end{table}

\subsection*{Potentially new van der Waerden numbers}
We find $w_2(10; 3,3,3) = 56$: the lower bound by the certificate in the appendix, the upper bound
by an unsatisfiability answer of CaDiCaL, with a DRAT proof log checked with
drat-trim~\cite{WetzlerHeuleHunt2014}; the proof log will be made available.

We also find $w_2(6; 3,9) = 115$: the lower bound by the certificate in the appendix, the upper bound
by unsatisfiability answers of CaDiCaL for all cases of a complete case split, so far without proof
logs; the case split uses the known values $w_2(r; 3,9)$ for $r \le 5$
\cite{Ahmed2009,Kouril2012}. The value was already reported by the author, together with the
certificates, in~\cite{Wagner2026data}.

\section{Cases with all lengths at least $3$}\label{sec:three}

Now consider 3-, 4- and 5-colour cases in general, i.e.\ $k_i > 2$.

Table~\ref{tab:bounds} shows new and old lower bounds for some of these cases. Interesting in
particular are $W(4; 3,3,4,4)$, for which a valid colouring was found which exceeds the previous
one by more than 30, as well as $W(5; 3,3,3,3,4)$, which is the case closest to the open question
of the case $W(5; 3)$, for which only the lower bound $W(5; 3) > 170$ is
known~\cite{HeuleVanMaaren2009,Heule2017}.

\begin{table}[ht]
\centering\small
\begin{tabular}{rlr@{\,}l>{\raggedright\arraybackslash}p{4.6cm}}
\toprule
$r$ & lengths & \multicolumn{2}{l}{value or lower bound} & found by \\
\midrule
3 & $3,3,3$ & $=$ & $27$ \cite{Chvatal1970} & \\
  & $3,3,4$ & $=$ & $51$ \cite{BeelerONeil1979} & \\
  & $3,3,5$ & $=$ & $80$ \cite{LandmanRobertsonCulver2005} & \\
  & $3,4,4$ & $=$ & $89$ \cite{LandmanRobertsonCulver2005} & \\
  & $3,4,5$ & $>$ & $163$ \cite{Ahmed2011} & \\
  & $3,5,5$ & $>$ & $256^{*}$ ($> 243$ \cite{Ahmed2011}) & tabu search \cite{Glover1989,Mouhib2026} \\
  & $4,4,4$ & $=$ & $293$ \cite{Kouril2012} & \\
  & $4,4,5$ & $>$ & $\mathit{293}$ & \\
  & $4,5,5$ & $>$ & $\mathit{294}$ & \\
  & $5,5,5$ & $>$ & $2173$ \cite{RabungLotts2012} & \\
\addlinespace
4 & $3,3,3,3$ & $=$ & $76$ \cite{BeelerONeil1979} & \\
  & $3,3,3,4$ & $>$ & $103^{*}$ ($> 100$ \cite{Ahmed2009}) & tabu search \cite{Glover1989,Mouhib2026} \\
  & $3,3,4,4$ & $>$ & $166^{*}$ ($> 131$ \cite{Ahmed2009}) & CaDiCaL \cite{BiereEtAl2024}, reflection symmetry assumed \\
  & $3,4,4,4$ & $>$ & $\mathit{294}$ & \\
  & $4,4,4,4$ & $>$ & $1048$ \cite{RabungLotts2012} & \\
\addlinespace
5 & $3,3,3,3,3$ & $>$ & $170$ \cite{HeuleVanMaaren2009} & \\
  & $3,3,3,3,4$ & $>$ & $196^{*}$ ($> \mathit{171}$) & CaDiCaL \cite{BiereEtAl2024}, multiplier symmetry assumed \\
  & $3,3,3,4,4$ & $>$ & $252^{*}$ ($> \mathit{172}$) & tabu search \cite{Glover1989,Mouhib2026} \\
  & $3,3,4,4,4$ & $>$ & $\mathit{296}$ & \\
  & $3,4,4,4,4$ & $>$ & $\mathit{1050}$ & \\
  & $4,4,4,4,4$ & $>$ & $2254$ \cite{RabungLotts2012} & \\
\bottomrule
\end{tabular}
\caption{Van der Waerden numbers for $r = 3$ with lengths $3 \le k \le 5$ and for $r = 4, 5$ with
lengths $k = 3, 4$. Values new in this note are marked with $*$; the old value is given in brackets.
Values in italics are not stated as such in the literature but follow directly from the cited
values.}\label{tab:bounds}
\end{table}

\section{Outlook}
Work on this project is very much ongoing, and this note is just presenting results. A more
thorough exposition of the results and the methods used in particular is in
a longer version of this note, in preparation. This includes explanation of problem reduction by use of the lemma
on colours of length $2$, a special case of \cite[Theorem~10]{Kullmann2010}, and adaptation of the algorithms. In particular, it will be explained why combining methods as such can be used more
effectively by assessing which cases they are especially useful for. Notwithstanding that, results presented here are
verified by multiple programs and can be checked independently from the certificates in the
appendix.

\section*{Acknowledgements}
I thank Prof.\ Aaron Robertson for his helpful advice and insights upon asking him
about the results.

\medskip
\subsection*{Use of AI}
For some results and parts of the preparation of the paper, AI was used, namely Claude Fable 5.2
and Claude Opus 5.5. This includes the implementation and execution of the search algorithms, partially
from pseudocode, and drafting the Lean implementation from natural language proofs, and language
editing as well as rechecking the literature. The choice of problems and the main mathematical ideas are due to the author; some observations
and auxiliary ideas arose in dialogue with the AI systems or were proposed by them, and were checked
by the author. In particular, an upper bound following from Lemma~\ref{lem:twos} and, after the search had been
adapted to the lemma, a reflection criterion (see Section~\ref{sec:methods}) were proposed by the AI
systems.
Certificates were checked by multiple programs: independently written checkers, Lean~4 and Agda
for the cases with $r \le 5$; upper bounds were obtained with CaDiCaL~\cite{BiereEtAl2024}, for
$r = 29, 30, 31$ with DRAT proofs checked by drat-trim~\cite{WetzlerHeuleHunt2014}.
The author takes full responsibility for the content.

\appendix
\section{Certificates}

Certificates are given in blocks of ten, where colour $i$ corresponds to its length $k_i$ in
$(k_1, \dots, k_r)$, and $n \in C_i$ is assigned the numeral $i$; for cases with more lengths $2$, the
colouring is given in the form $(C_1, \dots, C_r)$. Numbers on the left indicate the $n$ with which
the lines start.

\zert{$W(3; 3,5,5) > 256$}
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
1 & \texttt{2223321233\,2323211323\,3313323322\,3232222322\,2212322333} \\
51 & \texttt{1132322133\,2223233332\,1122223323\,3312322233\,3223213123} \\
101 & \texttt{3221232222\,1222212322\,3123332322\,3132223233\,3323322223} \\
151 & \texttt{3233332322\,2133221233\,3233223232\,2221222232\,3221121132} \\
201 & \texttt{3223332223\,2331323322\,2233233332\,3222133223\,2113133221} \\
251 & \texttt{232132} \\
\end{tabular}

\zert{$W(4; 3,3,3,4) > 103$}
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
1 & \texttt{4243244323\,2431413424\,2441224211\,3213434131\,1432144124} \\
51 & \texttt{4241433414\,2432233414\,2342244432\,1213311244\,2243414414} \\
101 & \texttt{144} \\
\end{tabular}

\zert{$W(4; 3,3,4,4) > 166$}
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
1 & \texttt{3313324333\,4424442323\,3133112434\,3334434322\,4221144141} \\
51 & \texttt{3411221234\,4334421333\,4414313323\,2334424244\,1431334441} \\
101 & \texttt{2334433421\,2211341313\,3112232243\,4334443432\,1144144242} \\
151 & \texttt{3332334443\,244144} \\
\end{tabular}

\zert{$W(5; 3,3,3,3,4) > 196$}
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
1 & \texttt{5533424454\,3252131155\,5151123552\,5325541443\,4251355522} \\
51 & \texttt{5553152434\,4145523525\,5321151555\,1131252345\,4424335553} \\
101 & \texttt{3424454325\,2131155515\,1123552532\,5541443425\,1355522555} \\
151 & \texttt{3152434414\,5523525532\,1151555113\,1252345442\,433555} \\
\end{tabular}

\zert{$W(5; 3,3,3,4,4) > 252$}
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
1 & \texttt{1545255115\,2114445431\,4345512542\,4445543432\,1254115255} \\
51 & \texttt{2433543325\,1414435544\,5335434545\,3324322445\,5125155514} \\
101 & \texttt{3235525554\,1152124441\,4155454454\,5441515434\,3124441242} \\
151 & \texttt{2441153252\,3555135354\,2453525225\,4524331324\,1554452431} \\
201 & \texttt{1534414555\,4253554545\,4332233544\,2243535454\,1453442445} \\
251 & \texttt{15} \\
\end{tabular}

\zert{$W(4; 2,3,4,4) > 94$}
\noindent\begin{tabular}{@{}r@{\quad}l@{}}
1 & \texttt{4343343433\,4243324344\,4224243433\,2323323434\,4244343334} \\
51 & \texttt{4344234341\,3322322343\,4344224243\,3243344433\,2443} \\
\end{tabular}

\zert{$W(10; 2,\dots,2,3,3,3) > 55$ (seven lengths $2$)}
\noindent $C_1, \dots, C_7$: $\{n\}$ for $n = 25,\allowbreak 26,\allowbreak 27,\allowbreak 28,\allowbreak 29,\allowbreak 30,\allowbreak 31$;\\
$C_{8} = \{1,\allowbreak 3,\allowbreak 7,\allowbreak 8,\allowbreak 14,\allowbreak 16,\allowbreak 17,\allowbreak 22,\allowbreak 34,\allowbreak 39,\allowbreak 40,\allowbreak 42,\allowbreak 48,\allowbreak 49,\allowbreak 53,\allowbreak 55\}$;\\
$C_{9} = \{5,\allowbreak 6,\allowbreak 9,\allowbreak 11,\allowbreak 18,\allowbreak 20,\allowbreak 23,\allowbreak 24,\allowbreak 32,\allowbreak 33,\allowbreak 36,\allowbreak 38,\allowbreak 45,\allowbreak 47,\allowbreak 50,\allowbreak 51\}$;\\
$C_{10} = \{2,\allowbreak 4,\allowbreak 10,\allowbreak 12,\allowbreak 13,\allowbreak 15,\allowbreak 19,\allowbreak 21,\allowbreak 35,\allowbreak 37,\allowbreak 41,\allowbreak 43,\allowbreak 44,\allowbreak 46,\allowbreak 52,\allowbreak 54\}$.

\zert{$W(12; 2,\dots,2,3,3,3) > 59$ ($9$ lengths $2$)}
\noindent $C_1, \dots, C_{9}$: $\{n\}$ for $n = 26,\allowbreak 27,\allowbreak 28,\allowbreak 29,\allowbreak 30,\allowbreak 31,\allowbreak 32,\allowbreak 33,\allowbreak 34$;\\
$C_{10} = \{1,\allowbreak 2,\allowbreak 5,\allowbreak 6,\allowbreak 12,\allowbreak 14,\allowbreak 15,\allowbreak 17,\allowbreak 21,\allowbreak 35,\allowbreak 38,\allowbreak 39,\allowbreak 45,\allowbreak 47,\allowbreak 48,\allowbreak 50,\allowbreak 54\}$;\\
$C_{11} = \{3,\allowbreak 4,\allowbreak 7,\allowbreak 9,\allowbreak 16,\allowbreak 18,\allowbreak 19,\allowbreak 24,\allowbreak 36,\allowbreak 37,\allowbreak 40,\allowbreak 42,\allowbreak 49,\allowbreak 51,\allowbreak 52,\allowbreak 57,\allowbreak 59\}$;\\
$C_{12} = \{8,\allowbreak 10,\allowbreak 11,\allowbreak 13,\allowbreak 20,\allowbreak 22,\allowbreak 23,\allowbreak 25,\allowbreak 41,\allowbreak 43,\allowbreak 44,\allowbreak 46,\allowbreak 53,\allowbreak 55,\allowbreak 56,\allowbreak 58\}$.

\zert{$W(17; 2,\dots,2,3,3,3) > 66$ ($14$ lengths $2$)}
\noindent $C_1, \dots, C_{14}$: $\{n\}$ for $n = 16,\allowbreak 20,\allowbreak 24,\allowbreak 27,\allowbreak 28,\allowbreak 29,\allowbreak 30,\allowbreak 32,\allowbreak 34,\allowbreak 35,\allowbreak 40,\allowbreak 41,\allowbreak 44,\allowbreak 55$;\\
$C_{15} = \{1,\allowbreak 7,\allowbreak 8,\allowbreak 10,\allowbreak 14,\allowbreak 17,\allowbreak 22,\allowbreak 23,\allowbreak 25,\allowbreak 31,\allowbreak 46,\allowbreak 47,\allowbreak 50,\allowbreak 51,\allowbreak 57,\allowbreak 59,\allowbreak 60,\allowbreak 62,\allowbreak 66\}$;\\
$C_{16} = \{3,\allowbreak 4,\allowbreak 6,\allowbreak 12,\allowbreak 13,\allowbreak 15,\allowbreak 33,\allowbreak 36,\allowbreak 37,\allowbreak 42,\allowbreak 43,\allowbreak 45,\allowbreak 52,\allowbreak 56,\allowbreak 58,\allowbreak 65\}$;\\
$C_{17} = \{2,\allowbreak 5,\allowbreak 9,\allowbreak 11,\allowbreak 18,\allowbreak 19,\allowbreak 21,\allowbreak 26,\allowbreak 38,\allowbreak 39,\allowbreak 48,\allowbreak 49,\allowbreak 53,\allowbreak 54,\allowbreak 61,\allowbreak 63,\allowbreak 64\}$.

\zert{$W(29; 2,\dots,2,3,3) > 65$ ($27$ lengths $2$)}
\noindent $C_1, \dots, C_{27}$: $\{n\}$ for $n = 2,\allowbreak 6,\allowbreak 8,\allowbreak 10,\allowbreak 14,\allowbreak 17,\allowbreak 19,\allowbreak 23,\allowbreak 27,\allowbreak 29,\allowbreak 30,\allowbreak 31,\allowbreak 32,\allowbreak 33,\allowbreak 34,\allowbreak 35,\allowbreak 36,\allowbreak 37,\allowbreak 39,\allowbreak 43,\allowbreak 47,\allowbreak 49,\allowbreak 52,\allowbreak 56,\allowbreak 58,\allowbreak 60,\allowbreak 64$;\\
$C_{28} = \{1,\allowbreak 5,\allowbreak 11,\allowbreak 12,\allowbreak 15,\allowbreak 16,\allowbreak 22,\allowbreak 24,\allowbreak 38,\allowbreak 40,\allowbreak 41,\allowbreak 45,\allowbreak 46,\allowbreak 48,\allowbreak 53,\allowbreak 57,\allowbreak 59,\allowbreak 62,\allowbreak 63\}$;\\
$C_{29} = \{3,\allowbreak 4,\allowbreak 7,\allowbreak 9,\allowbreak 13,\allowbreak 18,\allowbreak 20,\allowbreak 21,\allowbreak 25,\allowbreak 26,\allowbreak 28,\allowbreak 42,\allowbreak 44,\allowbreak 50,\allowbreak 51,\allowbreak 54,\allowbreak 55,\allowbreak 61,\allowbreak 65\}$.

\zert{$W(6; 2,\dots,2,3,9) > 114$ ($4$ lengths $2$)}
\noindent $C_1, \dots, C_4$: $\{n\}$ for $n = 51,\allowbreak 61,\allowbreak 70,\allowbreak 71$;\\
$C_{5} = \{8,\allowbreak 17,\allowbreak 18,\allowbreak 22,\allowbreak 23,\allowbreak 25,\allowbreak 30,\allowbreak 34,\allowbreak 40,\allowbreak 41,\allowbreak 47,\allowbreak 56,\allowbreak 68,\allowbreak 73,\allowbreak 75,\allowbreak 79,\allowbreak 81,\allowbreak 84,\allowbreak 92,\allowbreak 97,\allowbreak 98,\allowbreak 107,\allowbreak 108\}$;\\
$C_{6} = \{1,\allowbreak 2,\allowbreak 3,\allowbreak 4,\allowbreak 5,\allowbreak 6,\allowbreak 7,\allowbreak 9,\allowbreak 10,\allowbreak 11,\allowbreak 12,\allowbreak 13,\allowbreak 14,\allowbreak 15,\allowbreak 16,\allowbreak 19,\allowbreak 20,\allowbreak 21,\allowbreak 24,\allowbreak 26,\allowbreak 27,\allowbreak 28,\allowbreak 29,\allowbreak 31,\allowbreak 32,\allowbreak 33,\allowbreak 35,\allowbreak 36,\allowbreak 37,\allowbreak 38,\allowbreak 39,\allowbreak 42,\allowbreak 43,\allowbreak 44,\allowbreak 45,\allowbreak 46,\allowbreak 48,\allowbreak 49,\allowbreak 50,\allowbreak 52,\allowbreak 53,\allowbreak 54,\allowbreak 55,\allowbreak 57,\allowbreak 58,\allowbreak 59,\allowbreak 60,\allowbreak 62,\allowbreak 63,\allowbreak 64,\allowbreak 65,\allowbreak 66,\allowbreak 67,\allowbreak 69,\allowbreak 72,\allowbreak 74,\allowbreak 76,\allowbreak 77,\allowbreak 78,\allowbreak 80,\allowbreak 82,\allowbreak 83,\allowbreak 85,\allowbreak 86,\allowbreak 87,\allowbreak 88,\allowbreak 89,\allowbreak 90,\allowbreak 91,\allowbreak 93,\allowbreak 94,\allowbreak 95,\allowbreak 96,\allowbreak 99,\allowbreak 100,\allowbreak 101,\allowbreak 102,\allowbreak 103,\allowbreak 104,\allowbreak 105,\allowbreak 106,\allowbreak 109,\allowbreak 110,\allowbreak 111,\allowbreak 112,\allowbreak 113,\allowbreak 114\}$.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}